\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathcal F}
\newcommand{\sat}{\operatorname{sat}_{\rm VC}}
\newcommand{\vc}{\operatorname{VC}}
\newcommand{\one}{\mathbf 1}
\newcommand{\fb}{\mathbb F_2}

\hypersetup{pdftitle={An upper bound for VC saturation from cuts of a complete graph}}
\title{An upper bound for VC saturation from cuts of a complete graph}
\author{}
\date{}
\usepackage{xcolor}\selectcolormodel{gray}\hypersetup{colorlinks=true,allcolors=black,pdfborder={0 0 0},pdfauthor={},plainpages=false,pdfpagelabels,pdfdisplaydoctitle=true}
\begin{document}
\pagenumbering{roman}

\begin{titlepage}
\thispagestyle{empty}\setlength{\parindent}{0pt}
\vspace*{0.045\textheight}
{\sffamily\small PROOFS \& PEOPLE}\par\vspace{1.2em}
{\raggedright\Large\bfseries VC saturation with exponential base two\par}

\vspace{1.35em}\hrule height .4pt\vspace{1em}
{\small\textbf{AI-generated working draft.} ChatGPT wrote all of the mathematical text in this draft. The proposed arguments are being shared before independent human verification. The researchers who take this project forward are invited to check the proofs and their novelty, develop and rewrite the work, and become the co-authors of any resulting publication.
This project is offered through \href{https://proofsandpeople.org/}{\underline{Proofs \& People}}.\par}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000015}{\underline{Proofs and People project P000015}} to join the team or volunteer to coordinate it.\par}\medskip

\vspace{1.15em}
{\normalsize\bfseries Project question}\par\smallskip
{\small For d \(\geq\) 7 and n \(\geq\) \(3\binom{d}{2}\), the draft constructs a maximal family of VC dimension d-1 with \(3\cdot2^{d-1}-2\) members. The lower bound \(2^d\) then gives exponential base two, answering Problem 3 of \href{https://arxiv.org/abs/2005.12545}{VC-saturated set systems} in the negative. A second construction gives the same upper bound for sufficiently large d and n \(\geq\) \(48(d-1)\).\par}
\vspace{1em}
{\normalsize\bfseries Where to begin}\par\smallskip
{\small Check saturation for a new binary row and the coordinate-duplication lemma. Compare the labelled cut construction with the tetrahedron configuration and the earlier matrix-saturation constructions cited in the proof.\par}
\vfill
{\footnotesize\textbf{Research prompt dates.} 8--9 November 2026, Pacific time.\par
Prepared for handover on 9 November 2026.\par}
\end{titlepage}
\pagenumbering{arabic}

\maketitle
\vspace{-1.2em}
\vspace{0.6em}
\begin{abstract}
For $d\ge7$ and every $n\ge 3\binom d2$, we construct a maximal family of VC dimension $d-1$ with $3\cdot2^{d-1}-2$ members. A second construction works for every $n\ge48(d-1)$ when $d$ is sufficiently large. These constructions disprove the exponential lower bound proposed in Problem~3 of Frankl, Kiselev, Kupavskii and Patk\'os and determine the exponential growth rate for sufficiently large ground sets.
\end{abstract}

A binary family on $n$ coordinates shatters a coordinate set if it realizes every binary pattern there. The VC dimension is the largest size of a shattered set. We write $\sat(n,k)$ for the smallest size of an inclusion-maximal family of VC dimension $k$, where maximality means that adding any outside row raises the VC dimension.
Frankl, Kiselev, Kupavskii and Patk\'os~\cite[Problem~3]{fkkp} ask for a constant $c>2$ giving a lower bound $c^d$ for $\sat(n,d-1)$ in the large-ground-set regime.

\begin{theorem}\label{main}
For every $d\ge 7$ and $n\ge 3\binom d2$,
\[
\sat(n,d-1)\le 3(2^{d-1}-1)+1=\tfrac32\,2^d-2.
\]
\end{theorem}

Together with the lower bound $2^d$ stated in~\cite{fkkp} for the range in question, this places the saturation number within a factor of $3/2$ of that lower bound. In particular, for any sequence $n_d\ge3\binom d2$, the $d$th root of $\sat(n_d,d-1)$ tends to $2$.

\section*{The family}
Let $E=E(K_d)$ and use the coordinate set $E\times\{1,2,3\}$. Its incidence vectors give the classical binary tetrahedron configuration~\cite{dgmp,abdn}, as explained in the source discussion below. Identify sets with binary rows. For a nonempty cut $C$ of $K_d$ and a label $s\in\{1,2,3\}$, put
\[
r_{C,s}(e,t)=\one_{e\in C}+\one_{t=s}\pmod 2 .
\]
Let $\F$ contain all these rows and the all-ones row $\one$. A cut and its two complementary vertex shores determine one another up to switching the shores, so there are $2^{d-1}-1$ nonempty cuts. Rows with the same label distinguish distinct cuts. Rows with different labels can be compared on the third label to recover whether their cuts are equal, and equal cuts with different labels give different rows. Every $r_{C,s}$ takes both values on the three copies of each edge, so it differs from $\one$. This proves the claimed count.

\newpage
\section*{Sources and relation to earlier work}
\paragraph{The saturation problem and duplication.}
The matrix formulation was studied earlier by Dudek, Pikhurko and Thomason~\cite[Sections~2--3]{dpt}. Their forbidden matrix $K_d$ has all $2^d$ distinct binary columns, so, after representing family members as columns, their $\operatorname{sat}(n,K_d)$ is exactly $\sat(n,d-1)$. Their Theorem~4 already determines $\sat(n,2)=10$ for $n\ge4$. The duplication argument before their Theorem~1 is a direct predecessor of the extension step used here. Frankl, Kiselev, Kupavskii and Patk\'os~\cite[Theorem~2 and Proposition~4]{fkkp} give general bounds independent of $n$ and the duplication criterion we apply.

\paragraph{Restrictions missing one pattern.}
A restriction that realizes all binary patterns except one is the basic saturation certificate in this proof. Such nearly complete restrictions appear in~\cite[proof of Theorem~4]{dpt}, and the almost-shattering criterion in~\cite[Proposition~5]{fkkp} uses the same mechanism. The trace calculation below supplies these restrictions from three labelled translates of a binary linear space.

\paragraph{Cut spaces and codes.}
The cut-space dimension and its orthogonality to the cycle space are standard graph theory, as are spanning-tree bases. We use the account in~\cite[Section~1.9, Theorems~1.9.4--1.9.5]{diestel}. Graph incidence matrices and their row-space codes are studied by Dankelmann, Key and Rodrigues~\cite{dkr}. In the vector version of our construction, evaluation of linear forms on all nonzero binary vectors gives the classical simplex code. Grezet and Hollanti~\cite[Sections~2 and~4]{gh} describe its generator matrix and use coordinate restrictions and matroid ranks to study related codes. More broadly, the joint study of Hamming distance and VC dimension of binary codes appears in Hu, Weinberger and Shayevitz~\cite{hws}. These references provide standard ingredients and related applications for the coding viewpoint used here.

\paragraph{The tetrahedron configuration.}
Choose a vertex $0$ of $K_d$ and put $k=d-1$. Under binary incidence coordinates, edges $0i$ represent $e_i$ and edges $ij$ represent $e_i+e_j$. Thus the underlying vector set is the binary tetrahedron construction of Davydov, Giulietti, Marcugini and Pambianco~\cite[Section~3]{dgmp}, also described with attribution in~\cite[Section~2.2]{abdn}. The graph-to-span construction in~\cite[Section~4]{abdn} is another related use of graph connectivity in finite geometry.

\paragraph{Odd circuits and affine blocking sets.}
The fact that a binary vector configuration with only even circuits lies in an affine hyperplane is the standard characterization of bipartite binary matroids. We use the formulation recalled by Oxley~\cite[Section~1]{oxley}. The set meeting all affine subspaces of codimension three is an affine $3$-blocking set. The random-point argument for a linear-size such set is a specialization of the binary case of Bishnoi, D'haeseleer, Gijswijt and Potukuchi~\cite[Theorem~1.1 and its proof in Section~3]{bdgp}. Their Lemma~1.2 also relates affine blocking to the requirement that intersections span appropriate subspaces.

\paragraph{The proposed contribution.}
The construction proposed for verification is the specific three-label arrangement, with its zero-evaluation rows deleted and the all-ones row added, together with the classification of all rows that avoid its saturation witnesses. The sources above credit the established ingredients and comparable uses. The search carried out for this draft has not established priority of this combined construction, which remains a task for the project team.

\newpage
\section*{Traces on $d$ coordinates}
We use the standard cut--cycle orthogonality and rank facts from~\cite[Section~1.9]{diestel}.
For a coordinate set $T$, keep the chosen edges with their labels as a multigraph on the $d$ vertices, counting isolated vertices as components. Write $a_s$ for the row on $T$ indicating label $s$. The traces of all cuts, including the empty cut, form a vector space over $\fb$. Its size is $2^{d-b}$, where $b$ is the number of components. Indeed, the map sending a binary vertex colouring to its edge differences has a kernel consisting of the colourings constant on components.

Fix $|T|=d$. If its multigraph is disconnected, the number of traces of $\F$ is at most $3\cdot 2^{d-2}+1<2^d$. If it is connected, it has a unique cycle $D$, which can consist of two parallel edges. Let $L$ be the space of cut traces. It has dimension $d-1$ and is precisely the set of patterns of even parity on $D$. Since restriction to the connected multigraph distinguishes all cuts, the traces from the nonempty cuts with label $s$ are
\[
 (a_s+L)\setminus\{a_s\}.
\]
Set $b_s=|D\cap\{\text{edges of label }s\}|\pmod 2$. Thus $b_s$ says which of the two cosets is used by label $s$.

If the $b_s$ are all equal, even the addition of $\one$ leaves a pattern missing. Otherwise let $s$ be the label whose parity differs from the other two. Its coset misses $a_s$. When $T$ uses another label, $a_s\ne\one|_T$, so this pattern remains missing. In fact the two other offsets are distinct, because some coordinate belongs to one of their labels. Their punctured cosets together cover the opposite coset. When every edge of $T$ has label $s$, the two other offsets are zero and their coset omits the zero pattern. This pattern remains missing after including $\one$. We have proved both that $\F$ shatters no $d$-set and the following witness criterion.

\begin{lemma}\label{witness}
Suppose $T$ is connected, contains $d$ coordinates, uses a label other than $s$, and has $b_s\ne b_t=b_u$ for the other two labels $t,u$. Its trace on $\F$ consists of every pattern except $a_s$. Any row agreeing with $a_s$ on $T$ therefore shatters $T$ when added to $\F$.
\end{lemma}

Finally, take a spanning tree with every edge of the same label. Its $d-1$ coordinates realize all cut patterns bijectively when the empty cut is included. In $\F$, one label realizes all patterns except the all-ones pattern, and a different label realizes all patterns except the zero pattern. This proves $\vc(\F)=d-1$.

\newpage
\section*{Which rows can be added?}
Suppose that a binary row $f$ can be included while preserving VC dimension $d-1$. For each label $s$ put $X_s=\{e\in E:f(e,s)=1\}$ and form the graph $G_s$ of all edges that have at least one copy on which $f$ agrees with the label-$s$ indicator. For $\{s,t,u\}=\{1,2,3\}$ its edge set is
\[
 E(G_s)=X_s\cup(E\setminus X_t)\cup(E\setminus X_u).
\]
Two ways to use Lemma~\ref{witness} will suffice whenever $G_s$ is connected.
\begin{itemize}
\item If $f(e,t)=f(e,u)=0$, take the two copies of $e$ with labels $t,u$. They form a cycle with parities $0,1,1$ for $s,t,u$.
\item If $X_s$ contains a triangle and $f(w,t)=0$ for an edge $w$ outside that triangle and $t\ne s$, take the triangle with label $s$ and $w$ with label $t$. The unique cycle has parities $1,0,0$.
\end{itemize}
In either case connect the components by edges of $G_s$, taking an agreeing label on each new edge. These additions create no further cycles. The resulting connected multigraph has $d$ edges and satisfies Lemma~\ref{witness}. It witnesses $f$, contradicting the assumption. Thus neither configuration can occur for a connected $G_s$.

\paragraph{Some $G_s$ is disconnected.}
Take a nontrivial vertex partition with no $G_s$ edge across it, and let $C$ be its cut in $K_d$. On every $e\in C$, $f$ is zero at label $s$ and one at the other labels $t,u$. Thus $G_t$ and $G_u$ both contain the complete bipartite graph of crossing edges and are connected.

Consider any edge $e$ inside a shore and either $j\in\{t,u\}$. If $f(e,j)=1$, choose a vertex in the opposite shore. It makes a triangle in $X_j$ with $e$. There is a crossing edge $w$ outside the triangle, since $|C|\ge d-1$ and the triangle uses just two crossing edges. Now $f(w,s)=0$, contradicting the triangle configuration for $G_j$. Consequently $f(e,t)=f(e,u)=0$. If also $f(e,s)=0$, the two zero copies with labels $s,u$ give the parallel-edge configuration for $G_t$. Hence $f(e,s)=1$ on every inside edge. We have obtained exactly $f=r_{C,s}$.

\paragraph{Every $G_s$ is connected.}
Each edge has at least two one-valued copies, by the parallel-edge configuration. Some $X_s$ therefore has at least $\frac23\binom d2$ edges. For $d\ge7$,
\[
 \frac23\binom d2-1>\frac{d^2}{4}.
\]
By Mantel's theorem, as recorded in the triangle case of~\cite[Theorem~7.1.1]{diestel}, $X_s$ still contains a triangle after deleting any one edge. If another label $t$ had $f(w,t)=0$, a triangle avoiding $w$ would give the forbidden triangle configuration for $G_s$. Both other labels are therefore identically one. Apply the same argument with either of these full labels in place of $s$ to conclude that $X_s=E$ as well. Thus $f=\one$. This proves saturation on $3\binom d2$ coordinates.

\newpage
\section*{Passing to every larger ground set}
The extension uses the duplication argument already described in~\cite[Section~2, before Theorem~1]{dpt} and formalized for VC saturation in~\cite[Proposition~4]{fkkp}. No two rows of $\F$ differ in precisely one coordinate. For rows with the same label and different cuts, any edge where the cuts differ gives three differing coordinates. For rows with different labels and different cuts, compare them on the third label. The symmetric difference of the cuts is a nonempty cut of $K_d$, so this already gives at least $d-1$ differing coordinates. With equal cuts and different labels they differ on two whole copies of $E$. Finally, $\one$ differs from each cut row on at least one copy of every edge.

Choose a coordinate and replace it by any number of identical copies in all rows. Call the lifted family $\F'$. Its VC dimension is unchanged, since a shattered set cannot contain two copies and any set containing at most one copy has the same trace as its projection on the original coordinates.

Suppose $f'$ could be added to $\F'$ without increasing the VC dimension. Keep one representative of the copied coordinate together with all untouched coordinates. The restriction of $f'$ to these coordinates belongs to $\F$ by saturation of $\F$. This holds for every choice of representative. If $f'$ varied among the copies, two such restrictions would give two rows of $\F$ differing in precisely one coordinate. Hence $f'$ is constant on the copies and is already in $\F'$. This proves saturation of the lift and finishes the proof of Theorem~\ref{main}.

\section*{A linear-size ground set}
The graphical construction has a smaller starting ground set for some values of $d$. Asymptotically, the same bound on the number of rows is attainable with only linearly many coordinates.

\begin{theorem}\label{linear}
For all sufficiently large $k$ and every $n\ge48k$,
\[
\sat(n,k)\le 3(2^k-1)+1.
\]
\end{theorem}

Let $V=\fb^k$. Choose an affine $3$-blocking set $W\subset V\setminus\{0\}$, meaning that it hits every nonempty affine flat of codimension at most three. Affine blocking sets and their relation to spanning intersections are studied in~\cite{bdgp}. The following existence argument specializes the random-point proof of~\cite[Theorem~1.1, binary case]{bdgp}, with samples drawn outside the origin. We may take $|W|\le16k$ for all sufficiently large $k$. Indeed, draw $16k$ uniform samples from $V\setminus\{0\}$, with replacement. Each flat contains at least $2^{k-3}-1$ eligible points. There are $O(2^{3k})$ flats of the indicated codimensions, by counting systems of at most three linear equations. The union bound on missing any flat tends to zero since $2^3(7/8)^{16}<1$.

Our coordinates are $W\times\{1,2,3\}$. Replace each cut row by
\[
 r_{\ell,s}(v,t)=\ell(v)+\one_{s=t}\pmod 2
 \qquad (0\ne\ell\in V^*,\ s\in\{1,2,3\}),
\]
and again add $\one$. The evaluation code is a coordinate restriction of the binary simplex code described in~\cite[Section~2]{gh}. The construction deletes its zero codeword before taking the three labelled translates.

\newpage
The rank and parity argument for the graph applies verbatim with graphic rank replaced by linear rank. More explicitly, $k+1$ test vectors of rank below $k$ give at most $3\cdot 2^{k-1}+1$ patterns. At rank $k$, their unique dependence defines a circuit $D$, and the evaluations of all linear forms are precisely the patterns of even parity on $D$. The three punctured cosets therefore give the same witness criterion as in Lemma~\ref{witness}. A basis from one label is shattered. Another consequence we will use is that on a rank-$k$ test from just label $s$ whose circuit is odd, the unique missing pattern is zero. The two other labels both give $L\setminus\{0\}$, while label $s$ gives the other coset with $\one$ removed and the extra row restores $\one$.

Suppose $f$ is a row that can be added, and let $Z_s=\{v\in W:f(v,s)=0\}$. Its agreeing vectors for $s$ form the set
\[
 A_s=(W\setminus Z_s)\cup Z_t\cup Z_u.
\]
Whenever $A_s$ spans $V$, the following two configurations are impossible. The first is an element of $Z_t\cap Z_u$, by the circuit formed from its two labelled copies. The second is an odd circuit in $W\setminus Z_s$ and a vector $z\in Z_t\cup Z_u$ outside its span. Give the circuit label $s$ and use an agreeing off-group copy of $z$. In each case extend to rank $k$ with agreeing coordinates. The resulting $k+1$ coordinates have the displayed circuit as their unique dependence, so the witness criterion applies.

We use the standard affine characterization of a binary matroid with only even circuits, recalled in~\cite[Section~1]{oxley}. In vector language, a set of nonzero vectors with no odd circuit admits a linear form equal to one on all of it. To see this, prescribe value one on a basis of its span. The expression of any other vector in that basis has odd length, since its fundamental circuit is even. Thus each $Z_s$ lies in some affine hyperplane. Indeed, if $Z_s$ spans $V$ and contains an odd circuit, that circuit extends with zero-valued vectors in label $s$ to a rank-$k$ test, and the single-label witness above excludes $f$.

If $Z_s$ is empty and another group has a zero $z$, take a linear hyperplane $U$ avoiding $z$. The set $W\cap U$ meets every affine hyperplane of $U$, so it spans $U$ and contains an odd circuit. Otherwise it would be contained in an affine hyperplane on which a form is one and miss the parallel hyperplane. Since $A_s=W$ spans $V$, this circuit gives the second forbidden configuration. Thus either $f=\one$ or all three zero sets are nonempty. Assume the latter.

\newpage
\paragraph{Zero sets in linear hyperplanes.}
We claim that if $Z_s\subset H$ for a linear hyperplane $H$, then $Z_s=W\cap H$. First, $W\setminus H$ spans $V$, as it meets the complement of each linear hyperplane by the hitting property. Thus $A_s$ spans $V$. Suppose $a\in(W\cap H)\setminus Z_s$ and an off-group zero $z$ differs from $a$. Choose a linear hyperplane $U\ne H$ containing $a$ and avoiding $z$. This is possible because $a,z$ are linearly independent and there are $2^{k-2}$ forms taking values zero and one respectively on them.

The set $(W\cap U)\setminus H$ spans $U$. Indeed, for any hyperplane $B$ of $U$, the set $U\setminus(H\cup B)$ is a nonempty affine flat of codimension at most three in $V$. The two forms on $U$ defining $U\cap H$ and $B$ can simultaneously take value one, whether they coincide or are independent. Express $a$ as a sum of independent vectors in $(W\cap U)\setminus H$. The number of summands is even, as seen by applying the defining form of $H$. They form, together with $a$, an odd circuit in $W\setminus Z_s$ whose span avoids $z$. This is impossible. Hence both nonempty off-group zero sets must be $\{a\}$, giving the forbidden circuit of two labelled copies of $a$. The claim follows.

\paragraph{Zero sets in affine hyperplanes.}
Suppose $Z_s\subset V\setminus H$ for a linear hyperplane $H$. The set $W\cap H$ spans $H$ and contains an odd circuit, since it meets every affine hyperplane of $H$. An off-group zero outside $H$ would make $A_s$ span $V$ and would give the forbidden odd-circuit configuration. Both other zero sets are therefore contained in $H$. By the preceding claim they are both exactly $W\cap H$. If $Z_s$ were a proper subset of $W\setminus H$, then $A_s$ would span $V$ and a common zero in the other groups would again be forbidden. Consequently $Z_s=W\setminus H$ and $f=r_{\ell,s}$, where $H=\ker\ell$.

The only case left is that each $Z_s$ is contained in a linear hyperplane $H_s$. Each equals $W\cap H_s$ by the claim. The hitting property supplies a nonzero vector of $W\cap H_t\cap H_u$, giving a forbidden common zero since $W\setminus H_s$ spans $V$. This proves saturation.

Finally, for distinct linear forms their disagreement set on $W$ contains at least two vectors: split the corresponding nonzero affine halfspace by a second independent form and use the hitting property on each part. Comparing two rows on the third label when their labels differ therefore proves that distinct slopes give distance at least two. With the same slope and distinct labels, or with one row equal to $\one$, distance at least two is immediate. The duplication argument now proves Theorem~\ref{linear}.

\section*{AI declaration}
ChatGPT (OpenAI) generated the construction, proposed argument, and draft in response to a prompt asking for a solution to the VC saturation problem of Frankl, Kiselev, Kupavskii and Patk\'os. The initial mathematical prompt was on 8~November~2026; follow-up prompts on attribution, disclaimers and submission were on 8--9~November~2026 (Pacific Time). AI-assisted checks and alternative formulations were used during development. ChatGPT also prepared the submission summary and formatting. This draft is offered for collaborative checking, understanding, and rewriting. Further AI assistance may be used for checking, examples, revision, or formalization, with this declaration updated accordingly. A subsequent literature audit added the source discussion and citations to distinguish standard ingredients and earlier related constructions from the combined construction proposed here. Priority of that combination remains subject to further literature review.

\newpage
\normalsize
\section*{Sources and proof ingredients}
\href{https://doi.org/10.1016/j.ejc.2022.103528}{Frankl, Kiselev, Kupavskii and Patkós} posed Problem 3 and developed the VC-saturated duplication framework. The related column-duplication device for saturated forbidden matrices appears in \href{https://doi.org/10.1007/s00373-012-1199-2}{Dudek, Pikhurko and Thomason}.
\par\medskip
The underlying projective configuration is the classical tetrahedron, discussed by \href{https://doi.org/10.3934/amc.2011.5.119}{Davydov, Giulietti, Marcugini and Pambianco} and \href{https://doi.org/10.1090/tran/9205}{Alon, Bishnoi, Das and Neri}. The specific claim to check is the use of three labelled copies of cuts to obtain a saturated set system with the stated size. The linear-ground-set variant uses the blocking-set viewpoint of \href{https://doi.org/10.1112/jlms.12938}{Bishnoi, D'haeseleer, Gijswijt and Potukuchi}.

\end{document}